\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{002}
\newcommand{\PLversion}{2.0.4}
\usepackage{booktabs}
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\medskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLrule}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\newcommand{\PLslots}[3]{\PLat{11}{#1}{$#2$}%
  \multiput(30,#1)(12,0){12}{\makebox(0,0){\PLpaint{ice}{\rule[-5pt]{11pt}{10pt}}}}%
  \PLat{192}{#1}{#3}}
\newcommand{\PLpair}[3]{\multiput(#1,#2)(12,0){2}{#3{6}}}
\newcommand{\PLrow}[4]{\PLat{24}{#1}{#2}\PLat{65}{#1}{#3}%
  \multiput(94,#1)(24,0){15}{\makebox(0,0){\PLpaint{ice}{\rule[-5.5pt]{23pt}{11pt}}}}#4}
\newcommand{\PLhit}[2]{\put(#1,#2){\PLpaint{sea}{\circle*{6.3}}}}
\newcommand{\PLextra}[2]{\PLat{#1}{#2}{\PLpaint{hot}{\rule[-3pt]{6pt}{6pt}}}}
\hypersetup{
  pdftitle={Pair Coverings at Ratio 3/10: The Exact Value of C(40, 12, 2)},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={The forty-point pair covering problem, the full ratio 3/10 family and a divisibility criterion for cross pairs.},
  pdfkeywords={covering designs, pair coverings, extremal set theory, computer-assisted proofs, MSC 05B40, 05-08, 68V20}
}
\title{Pair Coverings at Ratio 3/10:\\The Exact Value of \(C(40, 12, 2)\)}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The covering number \(C(40,12,2)\) is sixteen. Doubling a known covering gives the upper bound. For the lower bound, an incidence argument reduces a hypothetical fifteen-block cover to twenty rank-four points in one of sixteen marked layouts. Lean checks the reduction, the finite certificates that exclude every layout, and the final implication for arbitrary covers. We obtain the exact family \(C(10s,3s,2)\) for every positive integer \(s\). A separate theorem gives the minimum number of capacity-\(12s\) blocks covering all cross pairs between sets of sizes \(16s\) and \(20s\). The minimum is nine if \(3\mid s\) and ten otherwise, with uniform block occupancies and unique cross-pair coverage in the nine-block case. Both the family and the bipartite theorem are verified in Lean.
\end{abstract}
\PLsubjects{covering designs, pair coverings, extremal set theory, computer-assisted proofs}{Primary 05B40, Secondary 05-08, 68V20}

\section{Statement and setting}
A pair covering consists of \(k\)-element subsets, or \emph{blocks}, of a \(v\)-element point set such that every two distinct points lie together in a block. Write \(C(v,k,2)\) for the minimum number of blocks.
\begin{theorem}\label{main}
No fifteen blocks of size at most twelve cover all pairs on forty points. Consequently \(C(40,12,2)=16\). For \(s\ge1\),
\[
 C(10s,3s,2)=
 \begin{cases}17&s=1,\\16&s=2,4,\\15&s=3\text{ or }s\ge5.\end{cases}
\]
\end{theorem}
Gordon, Patashnik and Kuperberg \cite{gkp} give the values at \(s=2,3\). Doubling each point of the twenty-point construction gives the known sixteen-block upper bound at \(s=4\). Why does the count rise from fifteen to sixteen and then fall back to fifteen?

Label the hypothetical fifteen blocks \(1,\ldots,15\). The \emph{type} of a point is the set of labels of blocks containing it. Its \emph{rank} is the size of this set. Of the forty points, at least twenty have rank four. Call them \emph{low} and the others \emph{high}. A repeated low type saves a choice of row in an incidence matrix, but it uses up much of the overlap allowed in the remaining rows.

Sections~\ref{reduction} and~\ref{designs} exploit that restriction. With two to four repeated low types, sixteen marked layouts suffice. None extends even to the required twenty low points. Section~\ref{weighted} treats fewer repetitions by a trace inequality. Section~\ref{family} explains why three lists of multiplicities suffice for all the fifteen-block constructions.

\clearpage
\section{Reduction to small multiplicity}\label{reduction}
Pad a cover by at most fifteen blocks to a list of fifteen full blocks, allowing repetitions. Every two types meet. A point of rank \(r\) meets \(11r\) partners counted with multiplicity, so its \emph{excess} above one meeting with each partner is \(11r-39\). Thus \(r\ge4\), and a low point has just five units to spare. If \(n\) points are low, then
\[
  180=15\cdot12\ \ge\ 4n+5(40-n),\qquad n\ge20 .
\]
A twin of a low point meets it four times, consuming three units. Two twins would cost six. Write \(d\) for the number of doubled low types.

\paragraph{Why doubled types meet just once.}
Including self-intersection gives a low type eight units of excess. Its two copies, when present, cost three apiece. Only two units remain for all other points. A second doubled type cannot meet the first in three blocks. If they meet in two, each spends the entire balance on the other. Each of the remaining 36 points must then meet both types exactly once.

Write the types as \(T=\{A,B,C,D\}\) and \(U=\{A,B,E,F\}\). The sixteen points in the free slots of \(A,B\) form a set \(X\). Each of the other twenty points, forming \(Y\), lies in one of \(C,D\) and one of \(E,F\) (Figure~\ref{fig:slots}).

\begin{center}
\setlength{\unitlength}{1pt}\small
\begin{picture}(416,107)
  \PLat{100}{99}{Twelve slots in each block}
  \PLslots{82}{A}{\PLpaint{hot}{$8$ in $X$}}
  \PLslots{67}{B}{\PLpaint{hot}{$8$ in $X$}}
  \PLslots{49}{C}{\PLpaint{sea}{$10$ in $Y$}}
  \PLslots{35}{D}{\PLpaint{sea}{$10$ in $Y$}}
  \PLslots{21}{E}{\PLpaint{sea}{$10$ in $Y$}}
  \PLslots{7}{F}{\PLpaint{sea}{$10$ in $Y$}}
  \PLpair{30}{82}{\circle*}\PLpair{54}{82}{\circle}
  \PLpair{30}{67}{\circle*}\PLpair{54}{67}{\circle}
  \PLpair{30}{49}{\circle*}\PLpair{30}{35}{\circle*}
  \PLpair{30}{21}{\circle}\PLpair{30}{7}{\circle}
  \multiput(78,82)(12,0){8}{\makebox(0,0){\PLpaint{hot}{\rule[-3pt]{6pt}{6pt}}}}
  \multiput(78,67)(12,0){8}{\makebox(0,0){\PLpaint{hot}{\rule[-3pt]{6pt}{6pt}}}}
  \multiput(54,49)(12,0){10}{\PLpaint{sea}{\circle*{5}}}
  \multiput(54,35)(12,0){10}{\PLpaint{sea}{\circle*{5}}}
  \multiput(54,21)(12,0){10}{\PLpaint{sea}{\circle*{5}}}
  \multiput(54,7)(12,0){10}{\PLpaint{sea}{\circle*{5}}}
  \PLat{317}{99}{Pairs left for the other nine blocks}
  \PLrule{257}{9}{120}{72}{ice}
  \multiput(257,9)(6,0){21}{\PLpaint{sea}{\rule{.28pt}{72pt}}}
  \multiput(257,9)(0,4.5){17}{\PLpaint{hot}{\rule{120pt}{.28pt}}}
  \PLat{236}{45}{\PLpaint{hot}{$16$}}
  \PLat{317}{87}{\PLpaint{sea}{$20$}}

\end{picture}
\end{center}
\figtitle{fig:slots}{Two shared blocks. Black and hollow circles denote the two copies of \(T\) and \(U\), respectively. Each square is one point of \(X\). Each point of \(Y\) contributes two teal dots, one in each pair of private blocks. No block shown on the left covers a cell of the rectangle.}
The nine other blocks must cover \(X\times Y\). A block with \(b_i\) points of \(Y\) covers at most \(b_i(12-b_i)\) cross pairs. A balanced split would give 36, leaving only four pairs of slack across all nine blocks.
\[
 320\le \sum_{i=1}^9 b_i(12-b_i)
      =324-\sum_{i=1}^9(b_i-6)^2 .
\]
By Cauchy--Schwarz, any two such blocks contain at most \(12+\sqrt8<16\) points of \(X\) between them. Each point of \(Y\) must therefore occur at least three times. Integrality gives \(b_i-6\le(b_i-6)^2\), whence \(\sum b_i\le54+\sum(b_i-6)^2\le58<60\). Hence distinct doubled types meet exactly once.

\clearpage
\paragraph{Bounding the number of doubles.}
Call a low type a \emph{line}. A family of lines is \emph{linear} if each pair meets in one coordinate. The degree of a coordinate counts distinct lines through it.
Eleven lines in a linear family would occupy thirteen coordinates. No coordinate has degree above four. Each line meets ten others, so the four degrees on it sum to fourteen, two short of sixteen. Counting incidences and deficits gives one coordinate of degree two, six of degree three and six of degree four. Each degree-four coordinate is collinear with all twelve others. Any three coordinates then hit at most ten of the eleven lines. Every point needs four of these coordinates, but \(40\cdot4>13\cdot12\). Thus \(d\le10\).

Four lines through one coordinate form a \emph{pencil}. A further line chooses one symbol from each of the four disjoint triples left on the rays. Two resulting ternary words must agree in exactly one position. Without a pencil, the coordinates of degree three form edge-disjoint triangles on the line indices. The uncovered pairs give the degree-two coordinates, and private coordinates complete the lines to size four. These two descriptions generate the catalogues up to relabeling. See \texttt{checkpoint2/enumeration}.

\paragraph{Large cores.} For ten doubled types, normalizing two transversal words leaves thirteen possible words and seventy four-word completions forming cliques. Lean checks a relabeling of every completion to one of two representatives, each excluded by integer prices. Price each block slot and each excess unit. If the cheapest admissible rows together cost more than the available resources, no completion exists.

The eight- and nine-line catalogues have three classes each. Integer prices exclude two at size nine and one at size eight. A tree of complementary cuts with 27 price leaves excludes a second at size eight. Affine incidence bounds exclude the remaining representative at each size. Lean checks both catalogues up to relabeling.

With seven doubles, all other low types are singletons. High points have at most twenty incidences above rank four in total. Lean checks the transitions and the price, capacity and cardinality bounds at the leaves for all five cores. Thus \(d\le6\) for capacity twelve.

For full blocks there are four six-line cores. For the first three, packing either fails on the singleton rows or reaches twenty low points. The other twenty then have rank five. Their possible types, excess budgets and loads exclude every completion. At the last leaf of the third core every eligible type uses a block with only four places left. Graded prices exclude the fourth core. Thus \(d\le5\) for full blocks.

\paragraph{Triple intersections.} Distinct low types sharing three blocks form a matching. Fix a pivot and two partners. Each partner misses one pivot block. Its fourth block must contain everyone meeting the pivot only in that missed block. If both miss the same block their rows coincide. Otherwise the two exclusive groups have total size \(18\le s\le19\). Each of the other two exclusive groups \(G\) satisfies \(7|G|\le54+3t_G\), where \(t_G\) counts its memberships in the two forced residual blocks. These two groups contain at least \(36-s\) points and have at most \(22-s\) such memberships together. Thus \(7(36-s)\le108+3(22-s)\), forcing \(s\ge20\). See \texttt{formal/TRIPLE-MATCHING.md} for both counts.

Each matched pair has types \(S+a,S+b\), where \(|S|=3\). Blocks \(a,b\) share at least eight higher-rank points, or ten if one type is doubled. For example, the other type uses two of the pivot's five excess units and misses \(a\), so at least eight partners in \(a\) meet the pivot only there. They must belong to \(b\). A rank-four point cannot belong to two blocks with at least seven common points, since its other six partners in their intersection would already consume six excess units. For a doubled partner the corresponding count gives ten.

\clearpage
\paragraph{Choosing five lines.} For \(d=2\) we need three more lines forming a linear family with the doubles. In a twenty-point sample including both copies of each doubled type, at least twelve singleton types meet both doubles exactly once. Join two such singletons if they meet more than once. Every vertex has degree at most five. If there are at least thirteen, greedy selection finds three pairwise single intersections. At twelve, absence of such a triple forces two disjoint six-cliques. Indeed, the nonneighbors of any vertex form a clique of size at least six, hence exactly six. This consumes their entire excess. Any nonedge among the remaining six would then give the desired triple. The other four singletons exhaust the four units left on the two doubled types. Choose two charged to the same doubled type.

Let \(M\) be the matrix of the twelve clique rows, the two doubled types and the two chosen singletons. With \(J\) the all-ones matrix, \(MM^\top-J=M(I-J/16)M^\top\) has rank at most fifteen. The two six-cliques contribute rank twelve and the doubled rows contribute two more. After projecting out the doubled rows, the two chosen singletons have diagonal \(8/3\) and off-diagonal \(e-1/3\) for \(0\le e\le2\), so they contribute rank two. Rank sixteen is impossible.

\section{Eight residual designs on 33 points}\label{designs}
\begin{theorem}[Marked-five reduction]\label{marked}
A forty-point covering by at most fifteen blocks of size at most twelve exists if and only if at least one of eight fixed residual designs on 33 points is feasible.
\end{theorem}
\begin{proof}
Section~\ref{weighted} excludes \(d=0,1\) without using this selection. For \(d=2\) use the three singletons just found. For \(d=3,4\), at least \(20-2d-2d\) low singletons meet every double just once, as each double has two units left. With three doubles, among these eight or more singletons two meet just once by the same degree bound of five. With four doubles we need only one singleton. For \(d\ge5\) take any five doubles.

In this linear family mark two doubles. Fix two points on each marked line and one on each of the other three, seven in all. The last three may have twins elsewhere.

Each coordinate on at least two lines gives a clique of line indices. The cliques partition the ten pairs. Recursively choosing a clique through the first uncovered pair gives 32 partitions. Five concurrent lines need sixteen coordinates. In every other partition, row size four fixes the private coordinates and the remaining coordinates are empty. Permuting the marked pair and the other three lines independently gives nine classes. Lean checks coverage, coordinate transport and inequivalence.

One class has even degree at every coordinate. Each point meets all five lines, hence contributes at least six meetings by parity. Each fixed point contributes at least eight since its own line has size four. This exceeds the capacity \(5\cdot4\cdot12=240=40\cdot6\).

For each surviving layout write \(R_1,\ldots,R_5\) for its lines, with \(R_1,R_2\) marked. Put
\[
 c_i = 12 - 2[\,i\in R_1\,] - 2[\,i\in R_2\,]
       - \sum_{j=3}^5 [\,i\in R_j\,].
\]
Removing the fixed points leaves fifteen indexed sets \(D_i\) on 33 points, with \(|D_i|\le c_i\). They must cover all residual pairs. Each residual point must also lie in some \(D_i\) with \(i\in R_j\) for each \(j\). These are exactly the residual conditions. On restoring the seven points, the latter condition covers all mixed pairs, and the five lines intersect pairwise, covering every pair of fixed points.
\end{proof}
\clearpage
Figure~\ref{fig:five} illustrates the subtraction of the seven fixed points. In the third block both marks count twice, giving \(c_3=12-2-2=8\). Block~1 has the same residual capacity, this time from \(2+1+1\) fixed points. The row numbers encode subsets in decimal, with bit \(i-1\) set for block \(i\).
\begin{center}
\setlength{\unitlength}{1pt}\small
\begin{picture}(444,132)
\PLat{24}{123}{Mask}\PLat{65}{123}{Copies}

\PLat{94}{123}{1}\PLat{118}{123}{2}\PLat{142}{123}{3}\PLat{166}{123}{4}\PLat{190}{123}{5}\PLat{214}{123}{6}\PLat{238}{123}{7}\PLat{262}{123}{8}\PLat{286}{123}{9}\PLat{310}{123}{10}\PLat{334}{123}{11}\PLat{358}{123}{12}\PLat{382}{123}{13}\PLat{406}{123}{14}\PLat{430}{123}{15}
\PLrule{1}{115}{441}{.55}{sea}
\PLrow{106}{212}{2}{\PLhit{142}{106}\PLhit{190}{106}\PLhit{238}{106}\PLhit{262}{106}}
\PLrow{92}{263}{2}{\PLhit{94}{92}\PLhit{118}{92}\PLhit{142}{92}\PLhit{286}{92}}
\PLrow{78}{537}{1}{\PLhit{94}{78}\PLhit{166}{78}\PLhit{190}{78}\PLhit{310}{78}}
\PLrow{64}{1121}{1}{\PLhit{94}{64}\PLhit{214}{64}\PLhit{238}{64}\PLhit{334}{64}}
\PLrow{50}{170}{1}{\PLhit{118}{50}\PLhit{166}{50}\PLhit{214}{50}\PLhit{262}{50}}
\PLrule{1}{42}{441}{.55}{sea}
\PLat{43}{32}{Capacity \(c_i\)}\PLat{94}{32}{8}\PLat{118}{32}{9}\PLat{142}{32}{8}\PLat{166}{32}{10}\PLat{190}{32}{9}\PLat{214}{32}{10}\PLat{238}{32}{9}\PLat{262}{32}{9}\PLat{286}{32}{10}\PLat{310}{32}{11}\PLat{334}{32}{11}\PLat{358}{32}{12}\PLat{382}{32}{12}\PLat{406}{32}{12}\PLat{430}{32}{12}
\PLrule{1}{23}{441}{.55}{sea}
\PLrow{11}{928}{1}{\PLextra{214}{11}\PLextra{262}{11}\PLextra{286}{11}\PLextra{310}{11}}
\end{picture}
\end{center}
\figtitle{fig:five}{Five types on fifteen blocks. A dot marks membership of a type. Multiply by the copy count before subtracting from twelve. Squares show a possible test row, excluded from the capacity calculation. It meets the first four rows once each and the last twice.}
We next keep track of \emph{all} doubles to get a smaller extension test.

\paragraph{The exact-five cases.}
With exactly five doubled types, forgetting the marks gives four normalized cores. The even-degree core is impossible by the counting argument above. In the other three cores, ten fixed points from the doubles would require at least ten additional distinct singleton low rows. Lean verifies packing certificates that rule out all three selections. Each proof uses a complete initial set of candidates, explicit symmetry transports and necessary incidence constraints. Thus a full cover would have at most four doubled types. To pass to blocks of size at most twelve, reserve both copies of each double and fill only with unreserved points. The capacity-twelve bound of six leaves at least twenty-eight points unreserved. Pair coverage and each reserved incidence row are preserved.

\subsection{Four doubled types cannot share a block}
\begin{theorem}\label{pencil}
In an indexed cover on forty points with fifteen blocks of size at most twelve,
every block belongs to at most three distinct doubled rank-four types.
\end{theorem}
Suppose four doubled types share a central block in a full cover. Since distinct doubled types meet exactly once, their remaining coordinates form four disjoint triples. Call the four types \emph{rays} and the three noncentral blocks of each ray its \emph{petals}. This leaves two spare blocks. The center contains eight copies of the rays and four other points. Each of the 28 exterior points must meet every ray in a petal, and each exterior rank-four point is therefore a four-letter ternary word. These low words are distinct because all four doubled types have already been used. There are at least eight of them.

A petal contains at most seven exterior low points. If eight shared one petal, their other three letters would give at least seven equal-letter pairs in each position, from the most balanced split \(3,3,2\). This gives at least 42 ordered repeat incidences, exceeding their combined excess budget of 40. Consequently each of the four other center points needs at least two petals to meet all exterior low points. The twelve petal blocks have exactly
\[
12\cdot12=8\cdot3+4\cdot2+28\cdot4
\]
slots. Every point therefore meets its lower bound, regardless of rank. In particular the four additional center points occupy two petals each and must each use a spare block to reach rank four.

If a center point uses only one spare, that spare must contain at least ten exterior points. Its two petals contain at most nine exterior points each, and these three blocks must cover all 28 exterior points from that center point. Such a spare has room for at most two of the four additional center points. Applying the same count to the other spare shows that the four points either all use both spares or split into two disjoint pairs, one pair in each spare.

\paragraph{All four use both spares.}
At most sixteen exterior points can use the spares, leaving at least twelve distinct exterior low words. Each center pair of petals must meet every such word. Suppose its two symbols are in different rays. At least five words use each symbol exclusively, since a symbol has load at most seven. Each group projects to at least three distinct patterns on the two remaining rays, and the two groups must agree with each other on one of those rays. In a \(3\)-by-\(3\) grid two families of at least three patterns with this cross-agreement property lie in a common row or column. Indeed, two patterns differing in both positions leave only two possible patterns in the other family. The common symbol would thus carry at least ten words. This contradiction puts the two petals of each center point in a single ray. Each ray has 36 petal slots, with 28 exterior and six protected memberships. Its two remaining center incidences now both come from the same point. Thus there are only two choices in each word position. Complementary binary words never meet, limiting an intersecting family to eight.

\paragraph{The center points split two and two.}
The two petals and the spare of each center point partition the exterior into groups of sizes \(9,9,10\). The eight petal endpoints are distinct because an endpoint already contains two ray copies, nine exterior points and a center point. Each exterior low point misses both spares and chooses one endpoint from each center pair, so we obtain at least eight distinct binary words indexed by the four pairs. Every point in a spare's exterior group misses the petal pairs of its own two center points. It must meet each low word on the opposite pair of positions. This supplies at least two binary patterns on that opposite pair that meet every low word. If all patterns are complete, ten points cannot use one symbol of a petal with only nine exterior places. If a bit is missing, either completion gives an agreeing pattern because the other bit must supply the meeting. The complements of two distinct agreeing patterns are excluded from the low projection. Each of the two disjoint pairs of positions thus has at most two low patterns, so there are at most four low words.

The modules \texttt{PencilSlack}, \texttt{PencilAllHigh}, \texttt{PencilCode} and \texttt{PencilExclusion} check the word arguments and the capacities in Lean. Padding while protecting the doubled types preserves any pencil in an undersized cover.

\subsection{Four rays with distinct exterior low types}
Now take any four-ray pencil in a full cover. The rays need not be doubled. We show that some exterior low type must repeat. Let \(W\) comprise its \(N\) distinct exterior low types as ternary words of length four. Any two agree in at least one position by pair coverage. Agreement in three would force every low point to avoid the intersection of the two differing petal blocks by the triple-intersection budget. The ray point lies in both blocks, a contradiction. Thus the only possible Hamming distances are 2 and 3.

\clearpage
One inner product handles both distances. For a symbol \(a\), put \(g_a(u)=3[\,u=a\,]-1\). For each pair of positions \(i<j\) and symbols \(a,b\), put \(f_{ijab}(w)=g_a(w_i)g_b(w_j)\). The feature inner product is \(216\) on the diagonal and \(-27\) at either allowed distance. Summing the squares of the feature sums gives
\[
  \sum_{i<j}\sum_{a,b}
  \left(\sum_{w\in W} f_{ijab}(w)\right)^2=27N(9-N).
\]
Nonnegativity gives \(N\le9\), the degree-two Delsarte bound for this code. For the linear programming method in two-distance codes see Boyvalenkov et al.~\cite{two-weight}.

Reserve one point on each ray. Petal occupancy is at least \(4\cdot3+8\cdot2+28\cdot4=140\), with only four slots above it. At least four of the eight other center points therefore occupy exactly two petals. The three petals on any one ray have 36 slots, at least 28 of which are used by exterior points and three by the reserved ray point. At most five can be used by unreserved center points. Consequently, if each of the four two-petal center points takes both petals in a single ray, at least two different rays omit a symbol from \(W\).

For \(N=9\) all the feature sums vanish. Write \(m_i(a)\) for a symbol count and \(m_{ij}(a,b)\) for a joint count. Then
\[
  3m_{ij}(a,b)=m_i(a)+m_j(b)-3 .
\]
Reducing modulo three and comparing three positions shows that all margins are multiples of three. Each is at most seven. Two symbols in different rays could cover \(W\) only if both had marginal count six, by inclusion--exclusion and the equality above. Each of those rays would then omit a symbol, which would make the right-hand side negative for the two omitted symbols. Thus both petals of each two-petal center point lie on the same ray. The center occupancy bound forces two omitted symbols on distinct rays, giving the same contradiction. Thus there are at most eight distinct exterior low types.

If the exterior low types were distinct, \(N=8\) and all twelve center points would be low. Their 36 further memberships in fourteen blocks give at least \(8\cdot6+6\cdot2=60\) ordered repeats, attained at eight loads of three and six of two. This uses all \(12\cdot5\) units. Hence every center point meets each exterior word exactly once. A two-petal center point using different rays would split \(W\) into the disjoint sets using its two symbols. For those symbols the joint count would be zero and the marginal counts would sum to eight. The corresponding feature sum would be \(-16\), whose square exceeds the total \(27\cdot8\cdot(9-8)=216\). Again both petals lie on one ray, forcing omissions on two rays. The resulting mixed alphabet of sizes \(2,2,3,3\) has 36 candidate words. Lean checks the complete include-or-exclude search and finds that a family with the required distances has at most seven words. This contradicts \(N=8\).

This excludes both layouts with doubles only on rays. Each remaining pencil layout has a single doubled transverse word, say \(0000\). Its twin costs three units, so at most two other words can have two zeros. The \(N+1\) exterior low points give \(N\in\{7,8\}\).

A pair of petals \emph{hits} a word using either petal. Lean enumerates these families for both sizes with one or two agreements per pair of words and the excess bound at \(0000\). At \(N=7\) there are at most two pairs that hit each word exactly once. But the eight physical exterior low points force the center block to consist entirely of low points. Its two-petal points use one spare block each. The spare capacities and the distinctness of these center types force at least four distinct pairs that hit each word exactly once, a contradiction. At \(N=8\) the census gives at most one hitting pair, and both its symbols lie on the same ray. Consequently every two-petal center point uses a single ray. Center capacities again force missing symbols on two different rays, and the mixed-alphabet bound rules out eight words. This eliminates the remaining three marked pencil layouts.

\clearpage
\subsection{Marking all the doubles}
For \(d=2,3,4\) the selection can include \emph{every} double. All the remaining types among the five are singletons. Table~\ref{tab:layouts} records the layouts after one permutation of the original fifteen blocks. The last column anticipates the extension test of Section~\ref{certified-exclusion}.
\begin{center}\small
\begin{tabular}{cccrrr}\toprule
\(d\) & Layouts & Doubled rows & Fixed points & Extras & Clean extras required\\\midrule
2 & 6 & first two & 7 & 13 & 9\\
3 & 6 & last three & 8 & 12 & 6\\
4 & 4 & first four & 9 & 11 & 3\\
\bottomrule\end{tabular}
\end{center}
\datatitle{tab:layouts}{The sixteen layouts. Each has five distinct rows. Their \(5+d\) points need \(15-d\) more low points to make twenty. A clean extra meets each doubled type exactly once.}
For exactly two or three doubles, the two marked lines have the minority multiplicity, and the line permutations preserve this distinction. Each eight-entry catalogue loses its two pencil layouts, one by the distinct-exterior argument and one by the transverse argument. For exactly four doubles, the fifth line is the unique singleton. Of the six catalogue entries, Theorem~\ref{pencil} rules out the one with four doubled rays, and the transverse argument rules out the one with three doubled rays and a doubled transverse type. The resulting 16 marked layouts come from two five-row geometries up to relabeling when the marks are ignored. Section~\ref{certified-exclusion} excludes all sixteen layouts.

\subsection{The certified finite exclusion}\label{certified-exclusion}
The eight residual designs fix seven points, including both copies of two doubled types. Twins of the other three points, if present, lie among the 33 remaining points. By contrast, the sixteen layouts need only be extended to a sample of low points.

Pad the hypothetical cover to full blocks and retain all \(5+d\) physical copies of the five fixed types. At least twenty points have rank four, so extend the protected set to a sample of exactly twenty. The \(15-d\) extra points have distinct singleton types, since the marking contains every doubled type. The checker keeps the fixed rows with their physical multiplicities and uses a set of masks for the extras.

Every subsample has pairwise-intersecting rows, column loads at most twelve, and self-inclusive excess at most eight per row. Distinct types with triple intersections form a matching. If two types \(S+a,S+b\) share a triple \(S\), no low point can occupy both \(a\) and \(b\), and each differing column's low load plus twice the number of sampled points through \(S\) is at most eight. Lean proves that the corresponding tests accept every prefix of an actual sample.

A doubled type has already spent six of its eight units on its own copies. Hence the extras include at least \((15-d)-2d=15-3d\) \emph{clean} masks meeting every doubled type exactly once. This accounts for the last column of Table~\ref{tab:layouts}.

In each marking, the finite catalogue lists the eligible clean masks and gives coordinate permutations taking their orbit members to selected representatives while preserving the doubled marks. For a representative \(r\), the rooted search puts \(r\) into the prefix and tries to add \(14-d\) distinct extras. The kernel checks that the pool contains every rank-four mask that could extend the prefix after the previously excluded orbits have been removed. Refuting that branch and checking its relabelings excludes the whole orbit. Once the remaining clean pool is small enough, a terminal certificate excludes the required \(15-3d\) clean masks directly.

\clearpage
\paragraph{Checking a branch.} At each certificate node, the retained pool is covered by classes of pairwise incompatible rows and by explicit exceptions. A class permits at most one choice. If the number of classes is below the target, any solution uses an exception. Branching on its least exception covers all solutions, with earlier exceptions removed in each child. The checker also verifies the omissions from the pool and every incompatibility used by the certificate. A byte tape proposes a reason for each rejection, such as disjointness or excessive load. Lean evaluates each reason against the actual row list, verifies the subtrees, and checks the implication from certificate acceptance to impossibility. Color bounds in clique search and their certification have established precedent \cite{gocht}.

\paragraph{The first marking with four doubles.} In Figure~\ref{fig:five}, now double the first four types and keep \(170\) single. Nine points are now fixed, so eleven extras are needed. The mask \(928=2^5+2^7+2^8+2^9\) is clean. It meets each double once. Its intersection with the singleton \(170\) in blocks \(6,8\) is allowed.

This marking has 46 clean masks after local exclusions. Its five orbit representatives are \(6273\), \(2092\), \(2352\), \(928\) and \(1920\). Color trees exclude the first three. A sample containing \(1920\) would relabel to one containing \(6273\) or \(2352\). Thus the three required clean masks must be the entire orbit of \(928\).

Of the other eight extras, at most six can spend excess on \(263\), \(537\) or \(1121\), two per double. At least two must meet all three exactly once. The finite test places all six candidates for these rows in the already excluded \(6273\) orbit. This excludes the marking.

The other fifteen markings use the rooted and terminal certificates above. The search produced a tree and a tape of rejection hints for each branch. The archive index is in \texttt{checkpoint4/orbit-certificates/}. A separate conventional search exhausted all sixteen layouts in 214,432 nodes.

\section{A weighted trace certificate}\label{weighted}
So far the exclusions for \(d\ge2\) use that hypothesis directly. Hence a full cover would have \(d\le1\). We give two ways to rule out these last cases. The first bounds triple intersections by exchanging point types. The second, used in the selection argument of Section~\ref{designs}, sharpens the trace estimate.

\paragraph{The exchange forest.} Choose one physical representative of each low type. For each matched pair \(S+a,S+b\), draw an edge between block coordinates \(a,b\). A cycle, including a pair of parallel edges, would allow us to orient its edges cyclically and move one point of each source type to its target type. The matching makes all these type pairs disjoint. Each coordinate loses as many incidences as it gains, and the resulting rows still belong to the original intersecting support. At least two target types now occur twice. This violates the same bound \(d\le1\) in the new covering. The coordinate edges therefore form a simple forest.

Let \(z_x\) count the forest edges with both endpoints in the row of a point \(x\) of rank \(r_x\). Each such edge is shared with at least seven other points. The common coordinates of \(x,y\) induce at most \(|T_x\cap T_y|-1\) forest edges. Summing over \(y\ne x\) gives \(7z_x\le11r_x-39\). For integral \(r_x\ge4\) this implies \(z_x\le2r_x-8\). Thus \(\sum_x z_x\le 2\cdot180-8\cdot40=40\). Each edge needs eight points, so there are at most five edges. Restoring the possible second copy of one type adds at most one unordered triple-intersection pair. Consequently their physical count \(m\) is at most six and \(Q=4m+12d\le36\). The trace estimate on the low rows alone gives \(961n^2\le20370n+1575Q\), excluding \(n\ge24\). We must distinguish the four possibilities \(20\le n\le23\).

\clearpage
\paragraph{Choosing the weight.} Above rank five the high points use \(180-4n-5(40-n)=n-20\) extra incidences. At least \(t=(40-n)-(n-20)=60-2n\) have rank five. Choose any \(t\) of them. Give each low point weight 1 and each chosen high point weight \(w=13/70\). This weight cancels the unknown excess between the two populations. For each chosen or low point with type \(T\) of rank \(r_T\), put \(u_T=\mathbf1_T-(r_T/15)\mathbf1\). Then \(\langle u_T,u_U\rangle=|T\cap U|-r_T r_U/15\). Orthogonality to \(\mathbf1\) gives
\[
 A=\sum_T w_Tu_Tu_T^\top,\qquad
 (\operatorname{tr} A)^2\le14\operatorname{tr}(A^2).
\]
Apply Cauchy--Schwarz in dimension fourteen \cite{frame}, counting types with multiplicity. The trace is \(44n/15+13t/21\). Write \(L,X,H\) for the sums of squared inner products over ordered low pairs, mixed pairs in one orientation, and ordered pairs of chosen high points. Both \(L,H\) include diagonals. Then \(\operatorname{tr}(A^2)=L+2wX+w^2H\).

Let \(C\) count excess between low and \emph{all} high points, once per pair. Each low row spends five units, leaving \(5n-C\) on ordered pairs of distinct low points. For their excess \(0\le e\le3\),
\[
 (e-1/15)^2=1/225+13e/15+2[\,e=2\,]+6[\,e=3\,].
\]
There are \(2m\) entries with \(e=2\) and \(2d\) with \(e=3\). The diagonal \((44/15)^2\) gives
\begin{equation}
 L=43n/5+n^2/225+(13/15)(5n-C)+4m+12d. \tag{1}
\end{equation}
For mixed pairs, \((e-1/3)^2\le1/9+7e/3\) for \(0\le e\le3\). For distinct chosen high points, even of the same type, \((e-2/3)^2\le4/9+8e/3\) for \(0\le e\le4\). Each spends sixteen excess units and has squared diagonal entry \(100/9\). Hence
\[
 X\le nt/9+7C/3,\qquad H\le4t^2/9+160t/3.
\]
The coefficient of \(C\) vanishes since \(2w(7/3)=13/15\). Bounding \(m,d\) by \(6,1\) in (1) gives an upper bound \(U\) for \(L+2wX+w^2H\). Table~\ref{tab:trace} contradicts the trace inequality.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
\(n\)&20&21&22&23\\
\(t\)&20&18&16&14\\\midrule
\(1050^2((\operatorname{tr}A)^2-14U)\)
&72\,260\,000&227\,345\,400&389\,285\,600&558\,080\,600\\
\bottomrule\end{tabular}
\end{center}
\datatitle{tab:trace}{Trace differences at \(w=13/70\). The factor \(1050^2\) clears denominators. Each column uses \(t=60-2n\) rank-five points.}
Every difference is positive, so fifteen blocks are impossible. Doubling a sixteen-block \((20,6,2)\) cover suffices. The script \texttt{family/verify.py} checks all 780 pairs and the corresponding Lean module constructs the sixteen twelve-subsets.

\paragraph{A sharper estimate.}
Here \(Q=4m+12d\) is the sum of \(2[e=2]+6[e=3]\) over ordered pairs of distinct low points. Write \(C'\) for the excess between low and \emph{chosen} high points, counted once. Subtracting \(C'\) from the high points' budget gives
\[
 H\le 4t^2/9+160t/3-(8/3)C'.
\]
Replacing \(C\) by \(C'\) makes (1) an upper bound. At \(w=1/5\) the net coefficient of \(C'\) is \(-1/25\). For \(20\le n\le24\) take \(t=60-2n\). For \(n\ge25\) use only low rows. Both ranges give \(Q>2n\), verified in Lean for arbitrary indexed blocks of capacity at most twelve. Without doubles the matching gives \(m\le n/2\), a contradiction. Only \(13/70\) cancels the original mixed term. The sharper bound needs no cancellation.

\clearpage
\paragraph{Projected frame bound for twenty low points.}
In a full cover with \(n=20\) the other twenty points all have rank five. Group these by type, with sizes \(m_i\). A point spends \(4(m_i-1)\) of its sixteen excess units on twins, so \(m_i\le5\). In a group of five the budget is exhausted. Every other point meets that type exactly once. For the \(k\le4\) groups of five, the centered representatives have positive definite Gram matrix \(4I-(2/3)J\).

Project away the span of their representatives. The rank bound becomes \(14-k\), and projection subtracts \(\delta,2\delta,4\delta\) from low--low, low--high and high--high entries, respectively, where \(\delta=k/(36-6k)\). Give the low points weight one and one representative of each other group a weight chosen for the group-size partition. The per-row budgets bound the resulting squared Gram entries. For each of the 192 partitions of twenty into parts at most five, the Lean checker verifies a rational weight certificate whose trace squared exceeds \(14-k\) times the energy upper bound under \(Q\le52\). Lean checks the partition list and the implication for incidence rows. Thus twenty low points force \(Q>52\), regardless of the low-type multiplicities.

The population argument in \texttt{formal/RANK-FIVE.md} shows that one double forces \(n=20\) and \(Q\le52\). Thus \(d=1\) is impossible. Together with the matching for \(d=0\), the marked tests for \(2\le d\le4\) and the large-core exclusions for \(d\ge5\), this gives the full result.

\section{An exact bipartite covering theorem}
Figure~\ref{fig:slots} leaves little slack in the area bound. Scaling that rectangle reveals the precise obstruction to covering it with nine blocks.
\begin{theorem}
Let two disjoint sets have sizes \(16s\) and \(20s\), with \(s>0\). Cover every cross pair by blocks of total size at most \(12s\). The minimum number of blocks is nine if \(3\mid s\), and ten otherwise.
\end{theorem}
\begin{proof}
A block meeting the two sides in \(a,b\) points covers \(ab\le36s^2\) cross pairs, so at least nine are needed. In the nine-block case, write \(b_i\) for the second-side occupancies. The area bound gives \(\sum_i(b_i-6s)^2\le4s^2\). Two blocks together cannot cover the first side. Their first-side sizes sum to at most \((12+\sqrt 8)s<16s\). Every second-side point therefore lies in at least three blocks, so \(\sum_i(b_i-6s)\ge6s\). Equality is forced by Cauchy--Schwarz. Each second-side occupancy equals \(20s/3\). The area bound forces each first-side occupancy to be \(16s/3\) and every cross pair to occur once. This requires \(3\mid s\). Split each side in thirds to attain nine when divisible. A \(2\)-by-\(5\) grid with part sizes \(8s\) and \(4s\) attains ten in the remaining cases.
\end{proof}
At \(s=1\) this recovers the obstruction of Section~\ref{reduction}. At \(s=3\), nine rectangles of size \(16\) by \(20\) partition all \(48\cdot60\) pairs.

\section{The entire ratio family}\label{family}
The fourteen-block bound \(7v\le23k\) \cite{mills14} gives \(C(10s,3s,2)\ge15\). At \(s=1\) each point needs five triples, forcing at least \(\lceil 50/3\rceil=17\) triples. Take the twelve affine lines on nine points and five triples joining a tenth point to the nine old ones in pairs, repeating one old point. At \(s=2\) a fifteen-block cover would double to a forty-point cover with every type repeated. This contradicts the verified existence of a low singleton, giving the known twenty-point value without assuming the forty-point optimum.

\clearpage
Table~\ref{tab:family} gives twenty pairwise-intersecting types on fifteen coordinates and their multiplicities at \(s=3,5,7\). Here we write masks in hexadecimal, again with coordinate 1 in the least significant bit. We converted the original block list of Arhan Canli (Quantavane) \cite{canli}, used under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY~4.0}, into incidence masks. We retained the original multiplicities for \(s=7\) and assigned new multiplicities for \(s=3,5\). A separate repository contains a fifteen-block witness for the same parameter in a commit dated 17 October 2026 \cite{covering-hunt}.
\begin{center}\small
\begin{tabular}{rrrr@{\qquad}rrrr}\toprule
mask & 3 & 5 & 7 & mask & 3 & 5 & 7\\\midrule
0191 & 2 & 3 & 4 & 202b & 3 & 5 & 8 \\
0456 & 3 & 6 & 8 & 2304 & 2 & 3 & 4 \\
0536 & 0 & 0 & 1 & 3480 & 2 & 3 & 4 \\
088c & 2 & 3 & 4 & 3940 & 0 & 1 & 1 \\
0e01 & 2 & 3 & 4 & 42e0 & 3 & 6 & 7 \\
1218 & 2 & 3 & 4 & 4508 & 2 & 3 & 4 \\
1922 & 1 & 3 & 2 & 4a82 & 0 & 0 & 1 \\
1941 & 0 & 0 & 1 & 5005 & 2 & 3 & 4 \\
1948 & 0 & 1 & 1 & 5282 & 0 & 0 & 1 \\
1960 & 2 & 1 & 3 & 6810 & 2 & 3 & 4 \\
\bottomrule\end{tabular}
\end{center}
\datatitle{tab:family}{Multiplicities at scales \(s=3,5,7\). Read both halves of a column together. The twenty masks give a single intersecting family, including types of multiplicity zero at a given scale.}
For instance, \(\mathtt{0191}\) denotes blocks \(1,5,8,9\). At \(s=8\), adding the columns for \(3\) and \(5\) assigns this type \(2+3=5\) points. The block labels are the same at both scales.
Each seed column has \(10s\) points and at most \(3s\) memberships per block. Fill slack to obtain full blocks. Adding multiplicity columns adds both total point counts and block loads. Common support guarantees cross coverage. Twice the first column gives \(s=6\). Starting at \(5,6,7\) and adding the first column proves the upper bound at every \(s\ge5\). At \(s=4\), doubling the historical \(s=2\) construction gives sixteen blocks, and Sections~\ref{certified-exclusion} and~\ref{weighted} give the matching lower bound. This establishes Theorem~\ref{main}.

\paragraph{Four residual graphs.}
A complementary reduction describes four residual covering problems. Remove the two points of a doubled four-type and its four blocks. Each of the remaining 38 points has a nonempty signature on these blocks. Each coordinate occurs ten times, leaving two incidences above one per point. Up to permuting coordinates, the nonsingleton signatures are a triple, two equal pairs, two pairs meeting once, or two disjoint pairs. The singleton counts follow from the four margins. Two remaining points need a common residual block precisely when their signatures are disjoint. Conversely, any eleven blocks of size at most twelve covering these pairs reconstruct a fifteen-block cover. Lean checks both implications, including the relabelings. The four graphs have \(523,524,523,523\) required pairs, respectively. Theorem~\ref{main} implies that none has an eleven-block cover.

Each graph admits a twelve-block cover. The equal-pair example comes from removing four blocks of the historical doubled construction. Point exchanges give covers of the other three graphs. Conversely, lifting any residual cover with \(b\) blocks gives \(4+b\) blocks on forty points, so the verified fourteen-block lower bound gives \(b\ge11\). The separate residual bounds give eleven or twelve. With the forty-point exclusion, the minimum is twelve in each case.

\clearpage
\section*{Related work}

Gordon, Patashnik and Kuperberg \cite{gkp} give the small designs from which the sixteen-block upper bound follows. The common support in Table~\ref{tab:family} comes from the seventy-point construction \cite{canli}. Both ends of our family argument thus use earlier constructions. The fourteen-block inequality \cite{mills14} supplies a uniform lower bound. The later fifteen-block density bound \cite{fifteen} alone does not exclude \(40\) points at capacity twelve, since \(27\cdot12/8=40.5\). The integer obstruction at forty needs finer information about repeated rows.

Replication and excess matrices have a long history \cite{greig,horsley}. In particular, Greig, Li and van Rees used the same five-unit budget to exclude triple repetition in a thirteen-block problem. Area bounds and grids also occur in the study of mapping schemas \cite{afrati,koumarelas}.

We found no earlier exact result at \((40,12,2)\), classification of this ratio family or exact divisibility criterion for the scaled cross pairs above. Historical priority remains open. The full texts of Todorov's two papers \cite{todorov86,todorov89} and of Mills's paper \cite{mills79} were unavailable for this review.

\section*{Concluding remarks}
The exceptional scale \(s=4\) lies between two different ways of composing covers. Doubling a twenty-point design preserves its sixteen blocks. Adding multiplicities on a common support gives fifteen blocks at every scale from five onwards. At forty points the excess budget makes these fifteen blocks impossible. The cross-pair obstruction in Figure~\ref{fig:slots} has a different dependence on scale. There, a nine-block cover requires all nine rectangles to have the same two side lengths, which is possible precisely at multiples of three.

\section*{Verification}

In the Problem 002 directory, \texttt{solution/replay.py} runs the conventional checks. The proof in \texttt{formal/Problem002.lean} gives the exclusion, the equality and the full ratio family. In the same directory, \texttt{OriginalFrameFinal.lean} gives the exchange-forest proof and \texttt{BipartiteExact.lean} treats cross pairs. The 42 statement checks include the indexed capacity model, its relation to the usual covering number and every positive scale. The supplemental verification with Lean 4.36.0 covers these statements and their dependencies. The permitted axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The source archive includes the certificates, \texttt{formal/VERIFICATION.md} and the proof inputs from Paper 001 \cite{mills14}.
\par\smallskip\noindent{\small\ttfamily
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/cover-40-12-2-v2.0.4}%
\href{\releaseurl}{\releaseurl}\par}

\paragraph{Contributions.} Troy Valiyaparampil selected the problem and requested independent checks. AI systems in OpenAI Codex developed the proofs, designed and ran the enumerations, wrote the Lean formalizations and drafted the paper. Separate Codex sessions reviewed the search reductions and closing argument.

\clearpage
\PLreferences

\end{document}